\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage[authoryear,round]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Ga}{\mathbf G_a}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Bun}{\operatorname{Bun}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Fp}{\mathbf F_p}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Flatness and torsor descent in\\ Grothendieck's quotient questions\thanks{AI-produced. The results were found, proved and written by a run of GPT-6 Astra (OpenAI, ChatGPT Pro
mode) and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; see the closing paragraph for
who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it,
they are dedicated to the public domain under CC0~1.0.}\\[0.6em]
\large Cohomology and motives IV: schemes, XX}
\author{}
\date{30 November 2026}
\begin{document}
\maketitle
\begin{abstract}
The programme sheet among Grothendieck's Montpellier papers asks for
quotients without flatness and for classifications of principal bundles,
including bundles under finite groups. For a finitely presented closed
subgroup of a general linear group, we show that its homogeneous fppf
quotient is an algebraic space precisely when the subgroup is flat.
A finite commutative subgroup over the dual numbers shows why flatness
cannot be discarded. We also make the rigid-descent criterion precise,
give the full Hopf-algebra description of finite locally free torsors,
and describe every object and arrow of the affine $\alpha_p$-torsor
groupoid, where $\alpha_p$ is the kernel of Frobenius on the additive
group in characteristic $p$. The representability inputs are the standard quotient theorems;
the bundle-stack conclusions are applications of Hall--Rydh and of
Behrend's theorem as stated by Heinloth--Schmitt. These results separate
local classification from representability and finite group schemes from
finite \'etale groups.
\end{abstract}

\section{The quotient and classification questions}

This twentieth paper of \emph{Cohomology and motives IV: schemes}
treats the geometric descent questions on cote~26, scan~11 of the
Montpellier papers. The sheet asks about rings of definition for structures
without automorphisms, passage to a quotient without flatness, free actions
of $\GL_n$, and principal bundles under affine or finite groups
\citep[items (a), (c), (d), (f), (g)]{Montpellier26Programme}.
They are programme headings, rather than quantified conjectures. The
sheet's placement in Grothendieck's papers determines the historical
programme; attribution of the working hand is not settled by its
transcription. The margin alongside the bundle questions names Mumford,
Seshadri and Narasimhan.

Two issues make these questions substantive. A quotient that exists as a
sheaf need not be an algebraic space, and a torsor classification by
isomorphism classes forgets the automorphisms that govern descent and
moduli. Flatness controls the first issue for the homogeneous quotients
considered here. The groupoid, including its arrows, controls the second.
The finite non-\'etale case already exhibits both phenomena over very
small rings.

All rings below are commutative with identity. A group scheme is not
assumed commutative. Except in the general-site descent theorem, our
topology is fppf: coverings are jointly surjective families of flat
morphisms locally of finite presentation. A \emph{right $G$-torsor} is a
sheaf with a right $G$-action that is locally isomorphic to $G$ with its
right regular action. Its morphisms are equivariant maps. For an affine
group scheme these torsors are represented by schemes affine over their base, by effective
descent for affine morphisms \citep[Tags 0245, 049C]{Stacks}.
The definition does not itself assert that the represented torsor map
is flat when $G$ is not flat.

For a subgroup $G\subset H$, the notation $H/G$ means the fppf
sheafification of the presheaf of right cosets. A \emph{free} action is
free on the points valued in every test scheme. Equivalently, its action
relation maps monomorphically to the product of the space with itself
\citep[Tags 022Z, 07S1, 07S2]{Stacks}.
This includes tests over rings with nilpotents.

\subsection{The four precise conclusions}

\begin{maintheorem}[The homogeneous quotient and flatness]
\label{theorem-homogeneous-flatness}
Let $S$ be a scheme, $n\geq1$, and $G\subset H=\GL_{n,S}$ a closed
subgroup scheme of finite presentation over $S$. Then the fppf sheaf
$Q=H/G$ is an algebraic space if and only if $G\to S$ is flat.
When it is an algebraic space, $H\to Q$ is a $G$-torsor and is faithfully
flat and locally of finite presentation.

In particular, over
\[
 A=\mathbf F_2[\epsilon]/(\epsilon^2),\qquad
 B=A[x]/(\epsilon x,x^2),
\]
the primitive coproduct on $x$ makes $G=\Spec B$ a finite commutative
closed subgroup of $\GL_{2,A}$. It is not flat, and $\GL_{2,A}/G$ is
not an algebraic space.
\end{maintheorem}

The positive direction is the free-action quotient theorem of the
Stacks Project, Tag~06PH. The reverse direction applies its criterion
for algebraicity of the classifying stack $BG$ of $G$-torsors, Tag~06PL,
through extension and reduction of
structure group. Thus Theorem~A is a precise consequence of known
representability theorems, with an explicit obstruction to the unrestricted
flatness-free interpretation of the programme heading. It is not a claim
that every quotient by a nonflat group fails to exist.

\begin{maintheorem}[Rigid descent]
\label{theorem-rigid-descent}
Let $\mathcal C$ be a site with the fibre products below, let
$\mathcal F$ be a stack in groupoids on $\mathcal C$, and let $U\to S$
be a covering morphism. Suppose $\xi\in\mathcal F(U)$ has trivial
automorphism sheaf on the slice site over $U$, and its two pullbacks to
$U\times_S U$ are locally isomorphic. Then $\xi$ has exactly one descent
datum. That datum is effective, its groupoid of descents equipped with
an identification over $U$ is equivalent to the terminal groupoid, and
the descended object has trivial automorphism sheaf.

For a finite Galois extension $L/k$ and an fppf stack, a weaker hypothesis
suffices for descent of an object $\xi$ over $L$: if
$\Aut_{\mathcal F(L)}(\xi)=\{1\}$ and $\sigma^*\xi\simeq\xi$ for every
$\sigma\in\operatorname{Gal}(L/k)$, then $\xi$ descends to $k$, uniquely
up to a unique isomorphism compatible with its identification over $L$.
This second assertion gives trivial automorphisms over $k$, without
asserting triviality of the whole automorphism sheaf.
\end{maintheorem}

Here the terminal groupoid has one object and its identity arrow. Thus
rigidity makes the isomorphisms, their compatibility, and the descended
identification unique. Effective descent is still a hypothesis on the
category of structures, encoded by its being a stack. The theorem concerns
a chosen covering of a chosen base; it makes no assertion about a least
ring or least field among arbitrary possible bases of definition.

\begin{maintheorem}[The finite locally free torsor groupoid]
\label{theorem-hopf-torsors}
Let $R$ be a ring and $B$ a commutative Hopf $R$-algebra finite locally
free as an $R$-module. Put $G=\Spec B$, and write $\Delta$ and
$\varepsilon_B$ for the coproduct and counit of $B$; $\Delta$ need not be
cocommutative. The groupoid of fppf $G$-torsors over $\Spec R$ is
equivalent, contravariantly on coordinate algebras, to the following
groupoid. An object is a commutative $R$-algebra $C$, finite locally free
and faithfully flat over $R$, with a coaction that is a unital
$R$-algebra homomorphism $\rho:C\to C\otimes_R B$ satisfying
\begin{equation}\label{eq-coaction}
 (\rho\otimes\id_B)\rho=(\id_C\otimes\Delta)\rho,
 \qquad (\id_C\otimes\varepsilon_B)\rho=\id_C,
\end{equation}
such that the canonical map
\begin{equation}\label{eq-hopf-canonical}
 \beta:C\otimes_R C\longrightarrow C\otimes_R B,
 \qquad c\otimes d\longmapsto(c\otimes1)\rho(d)
\end{equation}
is an isomorphism of $R$-algebras. The algebra-side arrows are the coaction-preserving
$R$-algebra homomorphisms; they are automatically isomorphisms.

For every prime of $R$ the ranks of $C$ and $B$ agree, and the structure
map identifies $R$ with
$C^G=\{c\in C:\rho(c)=c\otimes1\}$. The equivalence commutes with
base change, and these descriptions glue on affine open covers of any
base scheme.
\end{maintheorem}

The coaction records the action on functions, including noncommutative
group schemes and infinitesimal ones. The isomorphism~\eqref{eq-hopf-canonical}
records simple transitivity. Faithful flatness ensures local existence;
the zero algebra shows that the canonical-map condition alone cannot
replace it over a nonempty base.

\begin{maintheorem}[All affine $\alpha_p$-torsors and their arrows]
\label{theorem-alpha-p-groupoid}
Let $p$ be prime, $R$ an $\Fp$-algebra, and
$\alpha_p=\Spec(R[t]/t^p)$ with additive coproduct. Form the groupoid
whose objects are $a\in R$ and whose arrows $a\to a'$ are $b\in R$
with $a'=a+b^p$. Composition is addition. It is equivalent to the
groupoid of fppf $\alpha_p$-torsors by
\begin{equation}\label{eq-alpha-normal-form}
 a\longmapsto T_a=\Spec(R[z]/(z^p-a)),
 \qquad \rho(z)=z\otimes1+1\otimes t.
\end{equation}
The arrow $b:a\to a'$ induces $T_a\to T_{a'}$ with coordinate pullback
$z'\mapsto z+b$. Writing $H^1_{\mathrm{fppf}}$ for the abelian group of
torsor isomorphism classes, we obtain
\begin{equation}\label{eq-alpha-classes}
 H^1_{\mathrm{fppf}}(\Spec R,\alpha_p)=R/R^p,
 \qquad \Aut(T_a)=\{b\in R:b^p=0\},
\end{equation}
where $R^p=\{b^p:b\in R\}$ is an additive subgroup. If $R=k[u]$ for
a perfect field $k$ of characteristic $p$, the classes of $u^m$,
$m\geq1$ and $p\nmid m$, form a $k$-basis of $R/R^p$.
\end{maintheorem}

The cohomology formula is the standard consequence of the Frobenius
sequence and affine additive-cohomology vanishing. The theorem writes
its whole groupoid explicitly, so that neither automorphisms nor the
direction of a map of coordinate algebras disappears from the classification.
It also proves that a finite group scheme may have infinitely many
pairwise nonisomorphic torsors over a fixed affine scheme.

\subsection{Known inputs and the contribution here}

The free-action quotient theorem and the algebraicity criterion for $BG$
are used at their exact statements \citep[Tags 06PH, 06PL]{Stacks}.
Affine descent and finite local freeness are standard descent results
\citep[Tags 0245, 05B2]{Stacks}. Theorem~B is a formal consequence of
the stack axioms, spelled out at the scope needed by the programme.
Theorems~C and~D give the corresponding coordinate and morphism descriptions;
no claim of priority is made for these classical torsor constructions.

\begin{center}
\begin{tabular}{p{0.27\textwidth}p{0.63\textwidth}}
\toprule
Conclusion & Exact relation to earlier results \\
\midrule
Theorem A & Specializes the flat quotient theorem and the criterion for
algebraicity of a classifying stack; includes the finite nonflat witness.\\[0.35em]
Theorem B & Makes the unique-descent consequence of the stack axioms explicit,
with separate general-site and finite-Galois hypotheses.\\[0.35em]
Theorem C & Writes affine torsor descent and simple transitivity as a
Hopf-algebra groupoid, preserving arrows, rank and invariants.\\[0.35em]
Theorem D & Spells out the groupoid underlying the Frobenius cokernel
description, including every morphism and automorphism.\\[0.35em]
Bundle stacks & Applies Hall--Rydh's Hom-stack theorem; the smooth curve case
is Behrend's theorem as stated by Heinloth--Schmitt.\\
\bottomrule
\end{tabular}
\end{center}

For recent exposition, the AI-produced lesson
\citet[Section 6, Appendix C, Theorem C.13, and Exercise 6]{OpenMathsQuotients2026}
separates local torsor triviality from flatness and geometric-point
stabilizers from schematic stabilizers. Its nonflat translation example
has a represented quotient. Our homogeneous-space criterion concerns the
additional smooth ambient group $\GL_n$. The lesson was written by GPT-6.1
Sol (OpenAI), Codex Ultra setting, in October 2026; the cited passages
are used with their stated scope.

The general moduli-stack theorem of
\citet[Theorem 1.2, p.~1634]{HallRydh2019Hom} permits a proper flat
finitely presented source without a projective embedding. For smooth
projective curves and reductive groups, the known smoothness and dimension
statement is recorded in \citet[Proposition 2.1.1, p.~426]{HeinlothSchmitt2010},
which credits Behrend's work. These results answer different aspects of
the bundle heading; classification by cocycles alone does not prove either
representability theorem.

\section{Proof overview}

The obstruction in Theorem~A is best detected by remembering torsors.
If the homogeneous coset sheaf were an algebraic space, taking its
quotient stack by the smooth ambient group would produce an algebraic
classifying stack for the subgroup. The known classifying-stack criterion
then forces flatness. The extension and reduction of structure group
must be carried out for sheaf torsors, so that this argument does not
assume flatness in order to prove it.

For Theorem~B, local isomorphisms are unique because an automorphism
sheaf is trivial. The sheaf condition glues them, and the same uniqueness
forces the cocycle. The stack axiom then gives effectivity. For a finite
Galois cover its iterated intersections are disjoint unions of the original
field, so automorphisms over that field suffice for this particular descent.

Theorem~C uses affine descent to pass from a locally trivial torsor to
its algebra. The canonical map is exactly the pullback of the torsor
identity. In the converse direction faithful flatness makes the torsor
itself a covering on which the diagonal section gives a trivialization.
Equalizers and ranks account for the remaining assertions.

For Theorem~D, affine additive-cohomology vanishing removes the additive
cocycle underlying an $\alpha_p$-torsor. Taking $p$th powers then gives
one descended parameter. The difference between two equivariant
coordinates is invariant, which determines every arrow, including those
invisible over fields with nilpotents removed. The final section checks
each hypothesis of the quoted moduli theorems separately.

\section{The homogeneous quotient}

This section gives the extension-of-structure-group argument without
assuming that the subgroup is flat.

\begin{lemma}[Extension and reduction of structure group]
\label{lemma-homogeneous-classifying}
Let $G\hookrightarrow H$ be a monomorphism of sheaves of groups on the
fppf site over $S$, and put $Q=H/G$. Give $Q$ its left $H$-action.
There is an equivalence between $G$-torsors and pairs $(E,f)$ consisting
of a right $H$-torsor and a map $f:E\to Q$ with
$f(eh)=h^{-1}f(e)$. It is natural under base change and on arrows.
Thus $BG\simeq[Q/H]$ as stacks of sheaf torsors.
\end{lemma}

\begin{proof}
For a right $G$-torsor $P$, form the contracted product
$E=P\times^G H$, the sheaf quotient of $P\times H$ by
$(p,h)\cdot g=(pg,g^{-1}h)$. A local section of $P$ identifies $E$
with $H$, so $E$ is a right $H$-torsor. The formula
\[
 f([p,h])=h^{-1}G
\]
is well defined, since replacing $(p,h)$ by $(pg,g^{-1}h)$ changes
the value to $h^{-1}gG=h^{-1}G$. It has the asserted equivariance.
An equivariant map of $G$-torsors induces a map of these pairs.

Conversely, given $(E,f)$, let $P=f^{-1}(G)$, where $G$ denotes the
identity coset in $Q$. It is stable under the right $G$-action.
Locally choose $e_0\in E(T)$. The section $f(e_0)$ of the quotient
sheaf lifts, after an fppf refinement, to $h\in H(T)$.
Then $e=e_0h$ belongs to $P(T)$. If $p,p'\in P(T)$, the $H$-torsor
identity gives a unique $h\in H(T)$ with $p'=ph$. Equivariance gives
$h^{-1}G=G$. By the definition of the quotient this holds locally
precisely when $h$ belongs to $G$, and local membership descends because
$G\hookrightarrow H$ is a monomorphism of sheaves. Thus $h\in G(T)$.
This proves simple transitivity on every test object and local existence
of sections, hence $P$ is a $G$-torsor. Maps of pairs restrict to maps
of these fibres.

The map $P\times^G H\to E$, $[p,h]\mapsto ph$, is an equivariant
isomorphism after any covering with a section of $P$, and therefore is
an isomorphism of sheaves. In the opposite composite the map
$P\to(P\times^G H)_{G}$ is $p\mapsto[p,1]$ and is an isomorphism
by the same local calculation. Both maps commute with morphisms and
with base change. They give mutually inverse equivalences, including
all arrows. No flatness of $G$ or of a represented torsor projection
has been used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem-homogeneous-flatness}]
If $G\to S$ is flat, it is flat and finitely presented. Its right
multiplication action on $H$ is free. The free-action quotient theorem
\citep[Tag 06PH]{Stacks} gives an algebraic space $Q$ and an fppf
$G$-torsor $H\to Q$, with the asserted flatness and presentation.

Conversely, suppose the quotient sheaf $Q$ is an algebraic space.
The group $H=\GL_{n,S}$ is smooth and finitely presented. Consequently
its quotient stack $[Q/H]$ is algebraic, by the flat-groupoid theorem
\citep[Tag 06FI]{Stacks}. The preceding lemma identifies it with $BG$.
The classifying-stack criterion \citep[Tag 06PL]{Stacks} implies that
$G\to S$ is flat and locally of finite presentation. In particular it
is flat, as required. Example~\ref{example-nonflat-finite-subgroup}
verifies the asserted finite group, embedding and nonflatness. Applying
the reverse implication just proved to that group gives the claimed
failure of algebraic-space representability.
\end{proof}

\begin{example}[A finite nonflat subgroup]
\label{example-nonflat-finite-subgroup}
Let $A$ and $B$ be as in Theorem~A. The formulas
\[
 \Delta(x)=x\otimes1+1\otimes x,\quad
 \varepsilon_B(x)=0,\quad \iota(x)=x
\]
define a commutative group scheme $G=\Spec B$ over $A$.
It embeds as the upper unitriangular subgroup of $\GL_{2,A}$ cut out
by $x^2=\epsilon x=0$, and it is not flat over $A$.
\end{example}

\begin{proof}
The relation $x^2=0$ is preserved by $\Delta$ because the characteristic
is two. The relation $\epsilon x=0$ is preserved because
$\epsilon(x\otimes1+1\otimes x)=0$ in $B\otimes_A B$.
The counit and antipode also preserve both relations.
Coassociativity and the counit identities hold on $x$ by expanding
the primitive formula, and on $A$ by $A$-linearity. The antipode
identity holds since $x+x=0$. These identities on algebra generators
prove all Hopf identities. The coproduct is symmetric, so the group
is commutative.

The assignment
$x\mapsto\left(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\right)$
respects the additive group law. On coordinate rings it is a surjection
from the coordinate ring of $\GL_{2,A}$ onto $B$: the off-diagonal
coordinate maps to $x$, the two diagonal coordinates to $1$, and
the remaining coordinate to $0$. Its kernel includes the displayed
relations and gives exactly $B$. Hence it is a closed immersion of
finite presentation.

As an $\mathbf F_2$-vector space, $B$ has basis $1,\epsilon,x$.
If this finite $A$-module were flat, it would be free over the local
Artinian ring $A$. A finite free $A$-module has even $\mathbf F_2$-dimension,
whereas $B$ has dimension three. Thus $G$ is not flat.
\end{proof}

The trivial torsor $G$ under itself nevertheless has represented orbit
quotient $S=\Spec A$. Indeed its identity section trivializes it, and
$(g,h)\mapsto(g,gh)$ has inverse $(g,g')\mapsto(g,g^{-1}g')$.
Its projection to $S$ is not flat. This explains why an epimorphism
of fppf sheaves must not be identified with an fppf morphism of schemes.
The same distinction occurs in the integral-base example following
\citet[Theorem C.13]{OpenMathsQuotients2026}.

The \emph{Finite Hopf check}, available through the
\href{\workbenchurl}{workbench}, independently evaluates the finite
algebra above in exact characteristic-two arithmetic. It checks all
$512$ associativity triples, $64$ coproduct-multiplicativity pairs, and
all $8$ elements for the coassociativity, counit and antipode identities.
The proof above does not rely on interpreting a numerical experiment
as a general Hopf-algebra theorem.

\begin{corollary}[The free general-linear action]
\label{corollary-free-general-linear}
If $\GL_{n,S}$ acts freely on an algebraic space $X$ over $S$, then
the fppf quotient $X/\GL_{n,S}$ is an algebraic space and the quotient
map is an fppf $\GL_{n,S}$-torsor.
\end{corollary}

This is exactly the specialization of the cited free-action theorem
\citep[Tag 06PH]{Stacks} to the smooth group $\GL_{n,S}$.
It is a known result, not an additional representability theorem.

\begin{example}[No common fixed point does not mean free]
\label{example-fixed-point-free-not-free}
Over $\mathbf Q$, let $\Gm$ act on itself by $x\cdot g=xg^2$.
There is no point fixed by the entire group, but every stabilizer
group scheme is $\mu_2$. The orbit sheaf is a point and the map to
that point is not a torsor for this action.
\end{example}

\begin{proof}
For a unit $x$, the equation $xg^2=x$ is exactly $g^2=1$, so its
stabilizer is $\mu_2$, and, for example, $g=2$ moves every geometric
point. Given two units $x,y$ on a test scheme, the equation
$g^2=y/x$ has a unit solution on the finite free cover obtained by
adjoining a square root of $y/x$. Thus all points become equivalent
fppf locally, and the orbit sheaf is the terminal sheaf.
Simple transitivity fails because $1$ and $-1$ act identically.
This example refutes the torsor conclusion under the weaker wording;
its quotient still exists.
\end{proof}

\section{Rigidity and the descent datum}

This section isolates exactly what the absence of automorphisms
contributes to descent.

\begin{proof}[Proof of the general-site part of Theorem~\ref{theorem-rigid-descent}]
Write $U_2=U\times_S U$ and $U_3=U\times_S U\times_S U$.
For any two objects $x,y$ over one test object, two isomorphisms
$x\to y$ differ by an automorphism of $x$. Thus, if $x$ has trivial
automorphism sheaf, its sheaf of isomorphisms to $y$ has at most
one section on every test object.

Apply this to the two pullbacks of $\xi$ over $U_2$.
By hypothesis their isomorphism sheaf has sections on a cover.
On pairwise intersections those sections agree by uniqueness; the
sheaf condition for isomorphisms in a stack glues them to a unique
isomorphism $\alpha:p_1^*\xi\to p_2^*\xi$.
On $U_3$, the two maps
\[
 p_{23}^*\alpha\circ p_{12}^*\alpha,
 \qquad p_{13}^*\alpha
\]
have the same source and target and hence agree. The pullback of
$\alpha$ along the diagonal of $U_2$ is the identity for the same
reason. Therefore $\alpha$ is a descent datum.

Effectivity of descent in the stack provides an object $\eta$ over
$S$ and an identification $\eta|_U\simeq\xi$ inducing $\alpha$.
For any two such marked descents the prescribed isomorphism over
$U$ is compatible on $U_2$, since both data equal $\alpha$.
Descent for morphisms gives a unique compatible isomorphism over
$S$. The resulting nonempty groupoid is therefore equivalent to
the terminal groupoid.

Finally, pull back $\eta$ to any test object $T\to S$.
An automorphism becomes the identity after the covering
$U\times_S T\to T$, because it is there an automorphism of a
pullback of $\xi$. The isomorphism-sheaf condition then makes it
the identity on $T$. This proves triviality of the descended
automorphism sheaf.
\end{proof}

\begin{proof}[Proof of the finite-Galois part of Theorem~\ref{theorem-rigid-descent}]
Put $\Gamma=\operatorname{Gal}(L/k)$. The map
\[
 L\otimes_k L\longrightarrow\prod_{\sigma\in\Gamma}L,
 \qquad a\otimes b\longmapsto(a\sigma(b))_{\sigma}
\]
is an isomorphism. On its $\sigma$-component the two pullbacks
of $\xi$ are $\xi$ and $\sigma^*\xi$, up to the coherent pullback
identifications. The assumed isomorphism exists, and is unique
because $\Aut_L(\xi)$ is trivial; the same holds for every conjugate.
These unique componentwise isomorphisms give an isomorphism on the
whole double intersection.

The triple tensor product likewise is a product of copies of $L$.
On each component the two maps in the cocycle identity are
isomorphisms between the same conjugates, so they agree by uniqueness.
The identity condition follows on the identity component. Thus this
is an effective descent datum for the finite \'etale cover
$\Spec L\to\Spec k$. The uniqueness argument for marked descents
uses the sheaf of isomorphisms exactly as above. An automorphism
over $k$ is the identity after this cover, hence is the identity.
No conclusion about its values on all nonreduced $k$-schemes is used.
\end{proof}

\begin{example}[Geometric points do not detect universal rigidity]
\label{example-infinitesimal-automorphisms}
Over a field $k$ of characteristic $p$, the trivial object of
$B\alpha_p$ has one automorphism on every geometric field point,
but its automorphism sheaf is nontrivial.
\end{example}

\begin{proof}
The automorphism group of the trivial $\alpha_p$-torsor on a test
scheme $T$ is $\alpha_p(T)$. For a field $K$, the equation
$b^p=0$ forces $b=0$. Over $k[\delta]/(\delta^2)$, however,
$\delta$ is nonzero and satisfies $\delta^p=0$. Translation by
$\delta$ is a nonidentity automorphism. This proves the asserted
distinction. It does not refute the finite-Galois conclusion,
whose intersections in the preceding proof are spectra of fields.
\end{proof}

\section{Cocycles and finite locally free torsors}

This section keeps the morphisms in the classification and then
translates them into coordinate algebras.

\begin{proposition}[The cocycle classification, with arrows]
\label{proposition-torsor-cocycles}
Let $G\to Y$ be an affine group scheme and $X\to Y$ any scheme.
For an fppf cover $\{U_i\to X\}$, right $G_X$-torsors trivializable
on that cover are described by sections
$g_{ij}\in G(U_i\times_X U_j)$ with $g_{ij}g_{jk}=g_{ik}$.
Changes of trivialization have the form
\begin{equation}\label{eq-cocycle-gauge}
 g'_{ij}=h_i^{-1}g_{ij}h_j,\qquad h_i\in G(U_i).
\end{equation}
These formulas give all equivariant isomorphisms; allowing refinements
describes every torsor. The isomorphism classes form
$H^1_{\mathrm{fppf}}(X,G_X)$, a pointed set in general and an abelian
group when $G$ is commutative. No flatness hypothesis on $G$ is
required for this covering-and-cocycle description.
\end{proposition}

\begin{proof}
The pointed-set classification and affine representability are the
standard descent theorem, stated with these conventions in
\citet[Theorem 7.1 and Proposition 6.2]{OpenMathsQuotients2026}.
We specify the arrows to pass from classes to the asserted groupoid.
For local sections satisfying $s_j=s_i g_{ij}$, a gauge family
as in~\eqref{eq-cocycle-gauge} defines the equivariant map to the
second torsor by $s_i\mapsto s'_i h_i^{-1}$.
The same identity is exactly its overlap compatibility.
Conversely every equivariant map has this form, uniquely on each
trivialization. These identifications respect composition and
refinement, giving the full groupoid assertion.

For abelian $G$, identification with derived first cohomology is
\citet[Tag 03AJ]{Stacks}. Multiplying cocycles gives the contracted
product law on classes; the trivial and inverse cocycles give its
zero and inverses. Commutativity ensures these operations respect
both the cocycle equation and the gauge relation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem-hopf-torsors}]
Let $P$ be a $G$-torsor. Since $G$ is affine, affine descent
represents $P$ by $\Spec C$. On a trivializing fppf cover,
the structural algebra is a base change of $B$. Finite local
freeness descends \citep[Tag 05B2]{Stacks}; therefore $C$ is
finite locally free over $R$. The torsor has sections locally
and is locally flat, so $P\to\Spec R$ is surjective and flat;
equivalently, $C$ is faithfully flat. The right action gives
the algebra coaction~\eqref{eq-coaction}.

The torsor identity is the isomorphism
\[
 P\times_R G\longrightarrow P\times_R P,
 \qquad (p,g)\longmapsto(p,pg).
\]
Taking its coordinate pullback gives exactly~\eqref{eq-hopf-canonical}.
This proves all conditions required of $C$.

Conversely, let $(C,\rho)$ satisfy the stated conditions. The
coaction identities define a right action on $P=\Spec C$.
A finite locally free algebra is finitely presented as an algebra:
locally a finite basis and its multiplication table give a finite
presentation. Thus faithful flatness makes $P\to\Spec R$ an fppf cover.
The isomorphism~\eqref{eq-hopf-canonical}, read contravariantly,
identifies $P\times_R G$ with $P\times_R P$ over the first
factor. After the cover $P\to\Spec R$, the diagonal is a
section of the latter projection. It therefore trivializes
the action. Hence $P$ is an fppf $G$-torsor.

An algebra homomorphism compatible with the coactions is
precisely an equivariant map of the corresponding schemes in
the opposite direction. Every equivariant map of torsors is
an isomorphism by the standard torsor property
\citep[Tag 03AG, after the definition]{Stacks}. This proves the asserted
equivalence, including its arrows.

At a prime of $R$, let $m$ and $q$ be the ranks of $C$ and
$B$. Faithful flatness gives $m>0$. The isomorphism $\beta$
gives $m^2=mq$, so $m=q$. Faithfully flat descent also gives
the equalizer
\[
 R\longrightarrow C\rightrightarrows C\otimes_R C,
 \qquad c\longmapsto c\otimes1,\ 1\otimes c.
\]
Under $\beta$ these maps become $c\mapsto c\otimes1$ and
$c\mapsto\rho(c)$. Thus $C^G=R$, with $R$ identified through
its injective structure map.

Every construction is compatible with tensoring by an
$R$-algebra: the coaction identities and $\beta$ tensor to
the corresponding identities and isomorphism; finite local
freeness and faithful flatness persist. For a general base
scheme apply the affine description on each affine open.
Compatible algebras, coactions and equivariant arrows glue
as quasi-coherent algebras and their relative spectra. The
inverse constructions agree on intersections by the
contravariant equivalence just proved. This proves the
gluing and base-change assertions.
\end{proof}

The zero algebra over a nonzero ring satisfies
$0\otimes_R0\simeq0\otimes_RB$ but has empty spectrum.
It does not define a locally nonempty torsor. For a nonflat
finite group scheme, the trivial torsor still exists in
the sheaf sense, while its coordinate algebra need not
be flat. Thus the cocycle description of
Proposition~\ref{proposition-torsor-cocycles} remains valid,
but Theorem~C's finite locally free criterion cannot simply
be used with its flatness clauses removed.

\section{The inseparable finite-group example}

This section proves the normal form and the arrows of
Theorem~D over an arbitrary $\Fp$-algebra, including a
nonreduced one.

\begin{proof}[Proof of Theorem~\ref{theorem-alpha-p-groupoid}]
The algebra $C_a=R[z]/(z^p-a)$ is free of rank $p$ with basis
$1,z,\ldots,z^{p-1}$ and is faithfully flat. Its displayed
coaction respects the defining relation, since
$(z+t)^p=z^p+t^p$. On coordinate algebras the torsor map is
\[
 R[z,w]/(z^p-a,w^p-a)
 \longrightarrow R[z,t]/(z^p-a,t^p),
 \qquad z\longmapsto z,\quad w\longmapsto z+t.
\]
Its inverse sends $t$ to $w-z$. Both defining relations
are preserved because $(w-z)^p=0$ in the source. Therefore
$T_a$ is a torsor by Theorem~C.

We next obtain this form for every torsor. The additive
sheaf on an affine scheme has vanishing first fppf
cohomology: comparison with Zariski cohomology and affine
vanishing give
\citep[Tags 03P2, 01XB]{Stacks}
\[
 H^1_{\mathrm{fppf}}(\Spec R,\Ga)=0.
\]
Choose local sections $s_i$ of an $\alpha_p$-torsor on an
fppf cover $\{U_i\}$. Write $s_j=s_i+c_{ij}$.
Their additive cocycle satisfies $c_{ij}^p=0$.
Its class as a $\Ga$-torsor is zero, so there are
$b_i\in\Gamma(U_i,\mathcal O_{U_i})$ with
$c_{ij}=b_j-b_i$. One can obtain them by expressing the
local sections of the extended $\Ga$-torsor relative to
a global section. Consequently $b_j^p=b_i^p$ on overlaps.
The structure sheaf satisfies fppf descent, so these
powers descend to $a\in R$.

On $U_i$ send the point $s_i+c$ to the coordinate
$z=b_i+c$. This defines an equivariant isomorphism with
$(T_a)_{U_i}$. On overlaps,
$s_j+c=s_i+(b_j-b_i)+c$ gives the same coordinate by
either formula. The maps glue to an isomorphism of the
given torsor with $T_a$. This proves essential surjectivity.

An equivariant map $T_a\to T_{a'}$ gives a pullback
$C_{a'}\to C_a$. If $v$ is the image of $z'$, equivariance
means $\rho(v)=v\otimes1+1\otimes t$. Subtracting the
same identity for $z$ shows $v-z\in C_a^{\alpha_p}=R$
by Theorem~C. Thus $v=z+b$ for a unique $b\in R$.
The defining relation then gives $a'=a+b^p$.
Conversely every such $b$ defines the indicated
equivariant isomorphism, with inverse given by $-b$.
Composing two coordinate pullbacks adds their parameters.
This proves full faithfulness and the claimed composition
law, and therefore both descriptions in~\eqref{eq-alpha-classes}.

Finally, for a perfect field $k$,
$k[u]^p=k[u^p]$. Indeed Frobenius sends each polynomial
to a polynomial with exponents divisible by $p$, and
perfection supplies the $p$th root of every coefficient.
The usual monomial basis of $k[u]$ therefore decomposes
as those monomials with exponent divisible by $p$ and
those with positive exponent not divisible by $p$.
Passing to the quotient proves the asserted basis.
\end{proof}

For example, the classes of $u,u^{p+1},u^{2p+1},\ldots$
already give infinitely many different torsors on
$\mathbf A^1_k$. Over a reduced ring the automorphism
group in Theorem~D is zero, while over
$\Fp[\delta]/(\delta^2)$ it contains translation by
$\delta$. The classification of finite constant-group
torsors by the \'etale fundamental group applies to
finite \'etale torsors \citep[Tag 0BND]{Stacks}; it does
not replace this infinitesimal classification.

\section{What the principal-bundle stack represents}

This section supplies the separate representability
statements needed by the programme's bundle question.

For $f:X\to Y$ and a group scheme $G\to Y$, define
$\Bun_G(X/Y)(T)$ to be the groupoid of $G_T$-torsors
on $X_T=X\times_Y T$, for each $Y$-scheme $T$.
Equivalently this is the mapping stack $\Hom_Y(X,BG)$.

\begin{proposition}[Bundle stacks on proper families]
\label{proposition-proper-bundle-stack}
If $X\to Y$ is proper, flat and finitely presented and
$G\to Y$ is affine, flat and finitely presented, then
$\Bun_G(X/Y)$ is an algebraic stack, locally of finite
presentation over $Y$, with affine diagonal.
\end{proposition}

\begin{proof}
The stack $BG$ is algebraic by Tag~06PL. The trivial
torsor defines a representable fppf cover locally of finite
presentation; hence $BG\to Y$ is locally of finite
presentation. Its diagonal parametrizes equivariant
isomorphisms between torsors. After a cover trivializing
both torsors this diagonal is represented by $G$.
Affineness and finite presentation descend, so the
diagonal is affine and finitely presented. In particular
$BG$ is quasi-separated and has affine stabilizers.

The source $X\to Y$ has exactly the properness, flatness
and finite-presentation hypotheses in
\citet[Theorem 1.2]{HallRydh2019Hom}. That theorem makes
$\Hom_Y(X,BG)$ algebraic and locally of finite
presentation; its part~(iii) gives affine diagonal.
No projectivity assumption on $X\to Y$ is required.
\end{proof}

\begin{proposition}[The known smooth curve case]
\label{proposition-curve-bundle-stack}
Let $S$ be locally Noetherian, $C\to S$ a smooth
projective curve with geometrically connected fibres
of genus $g$, and $G\to S$ reductive. Then
$\Bun_G(C/S)$ is an algebraic stack, smooth and locally
of finite presentation over $S$. Its relative dimension
at a geometric fibre $s$ is $(g-1)\dim G_s$.
\end{proposition}

This is Behrend's theorem as stated by
\citet[Proposition 2.1.1, p.~426]{HeinlothSchmitt2010}.
Their formulation says locally of finite type;
over a locally Noetherian base this is locally of
finite presentation. The quoted smoothness and dimension
are additional known conclusions for curves and
reductive groups, and do not follow merely from the
preceding algebraicity statement.

\section{Scope of the programme and the remaining questions}

The five headings considered here now have precise
answers at the stated scope. Universal rigidity removes
the cocycle obstruction once local isomorphisms and
effective descent are available. For homogeneous
quotients inside $\GL_n$, flatness is both necessary
and sufficient. A free $\GL_n$-action has an algebraic-space
quotient, while the wording ``sans point fixe'' needs
the test-scheme meaning of freeness to give the torsor
conclusion. Affine principal bundles have the full
cocycle groupoid, and the proper-family and curve
representability assertions have the respective known
hypotheses stated above. Finite locally free groups
have the Hopf-algebra classification; infinitesimal
finite groups cannot be replaced by finite \'etale ones.

The sheet's parenthesis in item~(f) is uncertain between
readings involving ``exemple'' and ``courbes''. Neither
reading specifies a coarse moduli problem for arbitrary
bundles. A coarse space, a fine representing scheme,
and the stack of bundles are different objects; the
theorems here concern the last of these. A further coarse
moduli question must specify its class of bundles,
its equivalence relation and any intended stability
condition. The representability results quoted here
do not themselves assert such a coarse-space conclusion.
Likewise, the heading on rings of definition does not
specify a family of possible base rings or a minimum
operation. Theorem~B answers the effective-descent
question for each specified cover, without assigning
a theorem to that unspecified minimum problem.

Every mathematical assertion made in Theorems~A--D
and the propositions above has its proof or exact
known source. The broader unquantified headings are
not asserted as additional theorems.

\section*{Note on method}

The mathematics and text are AI-produced by GPT-6
Astra (OpenAI), ChatGPT Pro mode, on 30 November 2026.
The main statements were separately reconstructed
from their statements by the same model, before that
reconstruction was compared with these proofs.
The finite algebra was evaluated in exact arithmetic,
and the complete text received distinct mathematical
and expository readings. These are same-model checks,
not human verification. Before posting, on 30 November 2026, Claude Opus~5.5 (Anthropic) at effort max read every proof and every page and checked the cited lesson's numbered statements at its address.
No human has checked this paper.
The original text is dedicated to the public domain
under CC0~1.0. The \href{\workbenchurl}{workbench}
contains the original programs and their records;
the \href{\recordurl}{permanent records catalogue}
provides the address for the paper's eventual record.

\end{document}